\documentclass[11pt]{amsart}

\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage{xurl}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Opt}{\mathrm{Opt}}
\newcommand{\Alg}{\mathrm{ALG}}
\newcommand{\LazyTSP}{\textsc{Lazy-TSP}}

\title[Beating $1+\sqrt{2}$ for Open Online TSP]{Beating $1+\sqrt{2}$ for Open Online TSP via the Plastic Constant}
\author{Nelson Dsouza}
\address{Independent Researcher (ORCID: 0009-0008-5328-2722)}
\email{nelson@adaptiveweights.com}
\date{January 2, 2027}

\begin{document}

\begin{abstract}
For deterministic Open (Nomadic) Online Traveling Salesperson (TSP) on general metric spaces, the best known competitive-ratio upper bound has stood at $1+\sqrt{2} \approx 2.4142$ since Lipmann (2003) (generalized to $k$ servers by Bonifaci and Stougie, 2009). I lower this bound on all general metric spaces to the cube of the plastic constant, approximately $2.3247$, closing $23.58\%$ of the gap to the best known lower bound of approximately $2.0346$ on the real line. I analyze \LazyTSP$(\alpha)$, the zero-cargo specialization of the lazy algorithm of Balig\'acs, Disser, Mosis, and Weckbecker (2022, 2026) for open online dial-a-ride. Because an empty server can abort any schedule and return directly to the origin, two coupled inductive invariants close simultaneously at the unique real root of $\alpha^3 - \alpha - 1 = 0$. I prove tightness for all parameters at or above this root and derive a closed-form line lower bound.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

In the \emph{Open (Nomadic) Online Traveling Salesperson Problem} (Open Online TSP), a unit-speed server starts at a distinguished origin $O$ in a metric space $(M, d)$ at time $0$. Requests arrive dynamically over time, each revealing a point in $M$ at its release time. The server must visit every request at or after its release time and minimize the makespan, defined as the time the final request is served; unlike the closed variant~\cite{Ausiello1995,Ausiello2001}, the server does not need to return to $O$.

The closed problem on general metric spaces is settled at competitive ratio $2$~\cite{Ausiello1995,Ausiello2001}. For the open problem on the half-line $\mathbb{R}_{\ge 0}$, Balig\'acs, Disser, and Thelen~\cite{Baligacs2026HalfLine} narrowed the competitive ratio to $[1.646, 1.75]$, and Lu, Ren, and Liu~\cite{Lu2026HalfLine} settled it tightly at approximately $1.6588$. On the real line $\mathbb{R}$, the tight deterministic bound is approximately $2.0346$~\cite{Bjelde2021}, improving on earlier line analyses~\cite{Chen2019}. On \emph{all general metric spaces}, however, the best known deterministic upper bound has remained $1 + \sqrt{2} \approx 2.414214$ since Lipmann~\cite{Lipmann2003} (for a single server; generalized to $k$ servers by Bonifaci and Stougie~\cite{Bonifaci2009}), leaving a gap of roughly $0.3796$ above the inherited line lower bound of $2.0346$~\cite{Bjelde2021}. Table~\ref{tab:records} summarizes the status of deterministic Online TSP.

\begin{table}[t]
\centering
\caption{Deterministic competitive ratios for Online TSP across metric classes.}
\label{tab:records}
\begin{tabular}{@{}llccc@{}}
\toprule
Variant & Metric Class & Lower Bound & Prior Upper Bound & New Upper Bound \\
\midrule
Closed & General metric & $2.0$~\cite{Ausiello2001} & $2.0$~\cite{Ausiello2001} & -- \\
Open & Half-line $\mathbb{R}_{\ge 0}$ & $1.6588$~\cite{Lu2026HalfLine} & $1.6588$~\cite{Lu2026HalfLine} & -- \\
Open & Real line $\mathbb{R}$ & $2.0346$~\cite{Bjelde2021} & $2.0346$~\cite{Bjelde2021} & -- \\
\textbf{Open} & \textbf{General metric} & $2.0346$~\cite{Bjelde2021} & $1 + \sqrt{2} \approx 2.4142$~\cite{Lipmann2003,Bonifaci2009} & $\mathbf{1 + \psi = \psi^3 \approx 2.3247}$ \\
\bottomrule
\end{tabular}
\end{table}

Online routing problems related to Online TSP have been studied extensively across objective functions and adversary models. Early work on online dial-a-ride problems minimized completion time~\cite{Ascheuer2000,Feuerstein2001}. For Online TSP itself, researchers have investigated fair adversaries~\cite{Blom2001}, resource augmentation and generalized online routing~\cite{JailletWagner2008}, known request locations~\cite{Bampis2022}, learning-augmented predictions~\cite{Gouleakis2022,Hu2022,Bampis2023}, and randomized or high-dimensional variants~\cite{Abrahamsen2024}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[xscale=11.5, yscale=5.4]
  \draw[gray!25, thin] (1.00, 2.00) grid[xstep=0.05, ystep=0.10] (1.42, 2.70);
  \draw[->, thick] (0.99, 2.00) -- (1.445, 2.00) node[right, font=\small] {$\alpha$};
  \draw[->, thick] (1.00, 1.99) -- (1.00, 2.73) node[above, font=\small] {Ratio};

  \fill[orange!15] (1.21525, 2.00) rectangle (1.32472, 2.70);
  \node[orange!70!black, font=\scriptsize, align=center] at (1.270, 2.575) {open band\\for \LazyTSP};

  \draw[red!70!black, dashed, thick] (1.00, 2.41421) -- (1.42, 2.41421);
  \node[red!70!black, font=\scriptsize, anchor=west] at (1.423, 2.420) {$1+\sqrt{2}\approx 2.414$};
  \draw[gray!65!black, dotted, thick] (1.00, 2.0346) -- (1.42, 2.0346);
  \node[gray!60!black, font=\scriptsize, anchor=west] at (1.423, 2.045) {LB $\approx 2.035$};

  \draw[purple!80!black, very thick, domain=1.00:1.21525, samples=40]
    plot (\x, {1.0 + (4.0 + 4.0*\x - 3.0*\x*\x)/(3.0*\x)});

  \draw[blue!75!black, thin, dashed] (1.00, 2.00) -- (1.32472, 2.32472);
  \draw[blue!75!black, ultra thick] (1.32472, 2.32472) -- (1.42, 2.42);

  \fill[purple!80!black] (1.00, 2.66667) circle[x radius=0.004, y radius=0.008];
  \fill[purple!80!black] (1.21525, 2.21525) circle[x radius=0.004, y radius=0.008];
  \fill[blue!75!black] (1.32472, 2.32472) circle[x radius=0.005, y radius=0.010];

  \node[purple!80!black, font=\scriptsize, anchor=west] at (1.009, 2.668) {$8/3$};
  \node[purple!80!black, font=\scriptsize, anchor=south west] at (1.045, 2.535) {3-req.\ LB};
  \draw[purple!70!black, thin] (1.21525, 2.21525) -- (1.185, 2.115);
  \node[purple!80!black, font=\scriptsize, fill=white, inner sep=1pt, anchor=north] at (1.175, 2.115) {$\frac{1+\sqrt{7}}{3}\approx 1.215$};
  \draw[blue!70!black, thin] (1.32472, 2.32472) -- (1.352, 2.230);
  \node[blue!75!black, font=\scriptsize, align=left, anchor=north west] at (1.340, 2.228) {$(\psi,\,\psi^3)\approx(1.325,\,2.325)$};
  \node[blue!75!black, font=\scriptsize, anchor=south west] at (1.352, 2.482) {tight $1+\alpha$};
  \draw[blue!70!black, thin] (1.392, 2.480) -- (1.392, 2.392);

  \foreach \x in {1.00, 1.10, 1.20, 1.30, 1.40} {
    \draw (\x, 2.00) -- (\x, 1.985) node[below, font=\scriptsize] {\x};
  }
  \foreach \y in {2.00, 2.20, 2.40, 2.60} {
    \draw (1.00, \y) -- (0.992, \y) node[left, font=\scriptsize] {\y};
  }
\end{tikzpicture}
\caption{Exact competitive-ratio profile of \LazyTSP$(\alpha)$ on general metric spaces. For every $\alpha \ge \psi \approx 1.3247$, the ratio is exactly $1 + \alpha$ (Theorems~\ref{thm:main} and~\ref{thm:lb}). On $[1, (1+\sqrt{7})/3)$, a three-request instance on $\mathbb{R}$ forces the ratio to at least $1 + (4+4\alpha-3\alpha^2)/(3\alpha)$ (Theorem~\ref{thm:lb}).}
\label{fig:profile}
\end{figure}

In this paper, I follow the standard information-theoretic online model in which the online algorithm has unbounded computation time and may evaluate the optimal offline open tour length $\Opt(t)$ on the requests released up to time $t$ (matching~\cite{Ausiello2001,Bonifaci2009,Bjelde2021,Baligacs2026SIDMA}). I do not claim a new algorithmic template: \LazyTSP$(\alpha)$ is the exact zero-cargo specialization of the lazy algorithm $\textsc{Lazy}(\alpha)$ introduced by Balig\'acs, Disser, Mosis, and Weckbecker at WAOA~2022~\cite{Baligacs2022WAOA} and tightly analyzed in~\cite{Baligacs2026SIDMA} for open online dial-a-ride.\footnote{The published journal version~\cite{Baligacs2026SIDMA} lists J\'ulia Balig\'acs, Yann Disser, Nils Mosis, and David Weckbecker; the earlier preprint version \texttt{arXiv:2210.13850v2} (2023) listed Farehe Soheil in place of Nils Mosis.} For open online dial-a-ride, loaded cargo prevents a server from aborting directly to the origin, so $\textsc{Lazy}(\alpha)$ achieves a tight general-metric ratio of $1/2 + \sqrt{11/12} + 1 \approx 2.457$~\cite{Baligacs2026SIDMA}.

My observation is that setting cargo to zero enables a unified return-to-origin rule at cost $d(p(t), O)$, which drops the competitive ratio strictly below $1 + \sqrt{2}$ to the cube of the \emph{plastic constant} $\psi \approx 1.324717957244746$, defined as the unique real root of $\psi^3 - \psi - 1 = 0$.

Specifically, I prove three main results. First (Theorem~\ref{thm:main} and Corollary~\ref{cor:rational}), for every $\alpha \ge \psi$, \LazyTSP$(\alpha)$ is $(1 + \alpha)$-competitive on all general metric spaces. Setting $\alpha = \psi$ yields $1 + \psi = \psi^3 \approx 2.324717957$, improving upon Bonifaci and Stougie~\cite{Bonifaci2009} by $-0.089496$ and closing $23.58\%$ of the $[2.0346, 1+\sqrt{2}]$ gap, while exact rational witnesses $\alpha = 662359/500000 = 1.324718$ and $\alpha = 53/40 = 1.325$ certify ratios $1162359/500000 = 2.324718$ and $93/40 = 2.325$. Second (Theorem~\ref{thm:lb}), the bound $1 + \alpha$ is tight for every $\alpha \ge \psi$ via a single request, and on the real line $\mathbb{R}$ a three-request instance forces the competitive ratio of \LazyTSP$(\alpha)$ to at least $1 + (4 + 4\alpha - 3\alpha^2)/(3\alpha)$ for every $\alpha \in [1, (1+\sqrt{7})/3)$, leaving only the interval $(1.21525, 1.32472)$ open for \LazyTSP$(\alpha)$ itself (Figure~\ref{fig:profile}). Third, the proof uses only two coupled inductive invariants and elementary triangle inequalities.

\section{Model and Algorithm}
\label{sec:model}

Let $(M, d)$ be a geodesic metric space with distinguished origin $O \in M$. Geodesic metric spaces are the standard model for online TSP on general metrics~\cite{Ausiello2001,Bonifaci2009,Baligacs2026SIDMA}, allowing the server to move continuously along shortest paths and react to arrivals at any point.

\begin{definition}[Open Online TSP]
\label{def:model}
A finite instance $\sigma = \{u_1, \dots, u_m\}$ consists of requests, where each request $u$ specifies a release time $r(u) \ge 0$ and a location $x(u) \in M$ with $d(O, x(u)) \le r(u)$ (or more generally, any $r(u) \ge 0$; note that $\Opt(t) \ge \max(r(u), d(O, x(u)))$ holds in both conventions). For any $t \ge 0$, let $R_t := \{u \in \sigma : r(u) \le t\}$ denote the requests released by time $t$, and let $\Opt(t)$ denote the minimum makespan of an offline unit-speed trajectory starting at $O$ at time $0$ that visits $x(u)$ at some time $\ge r(u)$ for every $u \in R_t$. Write $\Opt(\sigma) := \max_{t \ge 0} \Opt(t)$. A deterministic online server starts at $p(0) = O$, moves at speed at most $1$ along geodesics in $(M, d)$ depending at each time $t$ only on $R_t$, and serves a request $u \in R_t$ at the first time $t' \ge r(u)$ such that $p(t') = x(u)$. An online algorithm is \emph{$c$-competitive} if its completion time on every finite instance $\sigma$ is at most $c \cdot \Opt(\sigma)$.
\end{definition}

Clearly $\Opt(t)$ is nondecreasing in $t$, and $\Opt(t) \ge \max(r(u), d(O, x(u)))$ for every $u \in R_t$. Collocated requests and repeated visits to the same point at later release times are treated as distinct requests in $\sigma$. Note that if a request $u$ arrives at $t = r(u)$ while $p(t) = x(u)$, it is served immediately at $t$ and still participates in $R_t$ and in the arrival test below.

\begin{definition}[\LazyTSP$(\alpha)$]
\label{def:alg}
Fix $\alpha \ge 1$. Write $p(t)$ for the server's position at time $t$. The server operates in one of four states (\emph{idle}, \emph{waiting}, \emph{homing}, or \emph{tour}) governed by two rules:
\begin{enumerate}[leftmargin=1.8em, itemsep=2pt]
  \item \textbf{Unified arrival rule (applies in every state).} Whenever one or more requests arrive at time $t$, batch all arrivals at $t$ into $R_t$. If
  \begin{equation}
  \label{eq:rule1}
    t + d(p(t), O) \le \alpha \cdot \Opt(t),
  \end{equation}
  immediately abort any active schedule or idle wait, move directly to $O$ at unit speed (\emph{homing}), and wait at $O$ until $t' \ge \alpha \cdot \Opt(t')$ (\emph{waiting}).
  \item \textbf{Start and idle rule.} Whenever the server is not homing and not executing a tour at time $t$:
  \begin{itemize}[leftmargin=1.4em, itemsep=1pt]
    \item If unserved requests exist in $R_t$ and $t < \alpha \cdot \Opt(t)$, remain at $p(t)$ (\emph{waiting}) until either a new arrival triggers Rule~1 or the clock reaches $\alpha \cdot \Opt(t)$.
    \item If unserved requests exist in $R_t$ and $t \ge \alpha \cdot \Opt(t)$, commit to a shortest open tour $S$ starting at $p(t)$ and visiting every currently unserved request in $R_t$ (\emph{tour}).
    \item If no unserved requests exist in $R_t$, remain at $p(t)$ (\emph{idle}) until the next arrival.
  \end{itemize}
\end{enumerate}
\end{definition}

When the server is in state \emph{idle} at time $t$ with no unserved requests and the next request arrives at time $t' > t$, Rule~1 checks whether $t' + d(p(t), O) \le \alpha \cdot \Opt(t')$. If Rule~1 triggers, the server homes to $O$ and waits until $\alpha \cdot \Opt$. Otherwise, because $\alpha \ge 1$ implies $t' \le \Opt(t') \le \alpha \cdot \Opt(t')$, the server enters state \emph{waiting} at $p(t)$ and starts the next tour at time $\alpha \cdot \Opt(t_{\mathrm{start}})$ (unless a later arrival triggers Rule~1). Thus the case $t' > \alpha \cdot \Opt(t')$ never occurs after an empty-unserved idle period.

\begin{proposition}[Finite termination]
\label{prop:term}
On any finite instance $\sigma$ with $|\sigma| = m$ requests, \LazyTSP$(\alpha)$ terminates after executing at most $2m$ tours (counting both completed and aborted tours) and serves every request in $\sigma$.
\end{proposition}
\begin{proof}
Each aborted tour can occur only upon the arrival of a new request triggering Rule~1; since distinct arrivals occur at at most $m$ distinct release times, at most $m$ tours are aborted. Each completed tour is initiated only when the unserved set $U_i$ is nonempty and finishes without interruption, serving all requests in $U_i$; thus at most $m$ tours complete. Together, at most $2m$ tours are started. After the final release time $r_{\max}$, no further abortions occur. If the server is homing, it reaches $O$ in finite time $d(p(r_{\max}), O)$; if it is waiting, the clock reaches $\alpha \cdot \Opt(r_{\max})$ in finite time; then it executes one shortest open tour visiting all remaining unserved requests and finishes.
\end{proof}

\begin{example}[Rule~1 abort vs.\ non-interrupted continuation]
\label{ex:exec}
Consider $(M, d) = \mathbb{R}$ with $O = 0$ and $\alpha = 53/40 = 1.325$. Suppose request $u_1$ arrives at time $r(u_1) = 1$ at $x(u_1) = +1$. Since $\Opt(1) = 1$ and $1 + d(0, 0) = 1 \le 1.325$, Rule~1 holds and the server waits at $O$ until $t_1 = 1.325$, then begins tour $S_1 = (0 \to +1)$ of length $|S_1| = 1$ (planned completion at $2.325$). At time $t = 2$, the server sits at $p(2) = +(2 - 1.325) = +0.675$.
\begin{itemize}[leftmargin=1.6em, itemsep=2pt]
  \item \emph{Abort branch:} Suppose $u_2$ arrives at $r(u_2) = 2$ at $x(u_2) = -2$. An optimal offline tour $0 \to +1 \to -2$ visits $+1$ at time $1$ and $-2$ at time $4 \ge 2$, so $\Opt(2) = 4$. Because $2 + d(p(2), O) = 2.675 \le 1.325 \cdot 4 = 5.30$, Rule~1 triggers: the server aborts $S_1$, returns to $O$ at time $2.675$, waits at $O$ until $t_2 = 5.30$, and executes $S_2 = (0 \to +1 \to -2)$ of length $4$, finishing at $9.30 = (1 + 1.325)\Opt(2)$.
  \item \emph{Continuation branch:} Suppose instead $u_2'$ arrives at $r(u_2') = 2$ at $x(u_2') = +3/2$. The offline tour $0 \to +1 \to +3/2$ arrives at $+3/2$ at time $3/2$ and waits until release time $2$, giving $\Opt(2) = 2$. Here Rule~1 checks $2 + 0.675 = 2.675 \le 1.325 \cdot 2 = 2.65$, which fails. Thus $S_1$ completes at $t_{\mathrm{end},1} = 2.325$ at $p_2 = +1$. Since $2.325 < 2.65$, the server waits at $+1$ until $t_2 = 2.65$ and then traverses $S_2 = (+1 \to +3/2)$ of length $0.5$, completing at $3.15 \le 2.325 \cdot 2 = 4.65$.
\end{itemize}
\end{example}

\begin{remark}[Relation to dial-a-ride and lookahead models]
\label{rem:darp}
In open online dial-a-ride~\cite{Baligacs2022WAOA,Baligacs2026SIDMA}, a server carrying loaded cargo cannot abort directly to the origin without first delivering or dropping cargo, which restricts the abort condition and yields the larger threshold $1/2 + \sqrt{11/12} + 1 \approx 2.457$. Setting cargo to zero restores direct homing to $O$ via~\eqref{eq:rule1}, mirroring how return-to-origin rules operate in fair-adversary and generalized online routing~\cite{Blom2001,JailletWagner2008}.
\end{remark}

If a tour starts with zero length ($|S_i| = 0$, for instance when $p_i = O$ and all requests in $U_i$ lie at $O$), it completes instantaneously at $t_{\mathrm{end}, i} = t_i$ and serves $U_i$. For clarity, let $S_1, S_2, \dots, S_k$ denote the subsequence of \emph{executed} tours (either completed or aborted) ordered by start time. If a tour $S_i$ is aborted by Rule~1 at some time $t \in [t_i, t_{\mathrm{end}, i})$, its completion time does not determine the makespan; only completed tours serve their entire sets $U_i$, and the final tour $S_k$ always completes (Proposition~\ref{prop:term}). Therefore proving the finish-time invariant on the start and length of every tour $S_i$ (as if it ran to completion) bounds the actual makespan $t_k + |S_k| \le (1 + \alpha)\Opt(t_k) \le (1 + \alpha)\Opt(\sigma)$.

\section{Inductive Invariants and Proof Structure}
\label{sec:overview}

The entire proof rests on two coupled inductive invariants tracked for every tour $S_i$ started at time $t_i$ from position $p_i$ with unserved set $U_i$ and offline value $O_i := \Opt(t_i)$:
\[
  \text{(a) } |S_i| \le O_i
  \qquad\text{and}\qquad
  \text{(b) } t_i + |S_i| \le (1 + \alpha) O_i.
\]
Here $|S_i|$ denotes the length of the tour committed to at time $t_i$ (even if later aborted). Whenever a tour $S_{i+1}$ starts at the origin $O$ via Rule~1, its start time satisfies $t_{i+1} = \alpha O_{i+1}$ and its length is at most $O_{i+1}$, so both invariants reset cleanly.

The heart of the analysis is a \emph{non-interrupted continuation}: $S_i$ completes without interruption at the location $p_{i+1} = x(u_{\mathrm{end}})$ of the final request $u_{\mathrm{end}} \in U_i$ served by $S_i$, and no subsequent arrival triggers Rule~1 before $S_{i+1}$ starts. Normalize $O_{i+1} = 1$, and let $a_f \in U_{i+1}$ be the first request of $U_{i+1}$ visited by a fixed optimal offline tour for $R_{t_{i+1}}$, with release time $t_f = r(a_f)$. Notice that I need \emph{no} auxiliary point from $R_{t_i}$ inside $\Opt(t_{i+1})$: the entire argument uses only $p_{i+1}$ and $a_f$.

Two mechanisms drive the constant $\psi \approx 1.324718$:
\begin{enumerate}[leftmargin=1.8em, itemsep=2pt]
  \item \textbf{Length invariant (a).} If $\Opt(t_{i+1})$ visits $p_{i+1}$ before $a_f$, shortcutting yields $|S_{i+1}| \le 1$ in one line. If $\Opt(t_{i+1})$ visits $a_f$ before $p_{i+1}$, then $|S_{i+1}| \le 2(1 - t_f)$, so the hard regime is $t_f < 1/2$. Non-interruption at the latest release time $t_r = \max_{u \in R_{t_{i+1}}} r(u)$ rules out $t_r \le t_{\mathrm{end}}$ whenever $2\alpha^2 > \alpha + 2$ ($\alpha > (1+\sqrt{17})/4 \approx 1.2808$). When $t_r > t_{\mathrm{end}}$, applying non-interruption at $t_f$ itself and canceling $O_i$ between the forward and backward triangle inequalities along $S_i$ closes $|S_{i+1}| \le 1$ for all $\alpha \ge \psi$.
  \item \textbf{Finish-time invariant (b).} If $t_{\mathrm{end}} \le \alpha$ (\textsc{wait}), then $t_{i+1} = \alpha$ and (b) follows from (a). Otherwise $t_{\mathrm{end}} > \alpha$ (\textsc{nowait}). The only tight configuration occurs when $\Opt(t_{i+1})$ visits $p_{i+1}$ before $a_f$ and the preceding tour $S_{i-1}$ also completed without interruption:
  \begin{itemize}[leftmargin=1.4em, itemsep=1pt]
    \item If $S_i$ started immediately after $S_{i-1}$ (\textsc{noint-nowait}), the invariants yield
    \[t_{i+1} + |S_{i+1}| \le 1 + O_i + O_{i-1} \le 1 + \frac{1}{\alpha} + \frac{1}{\alpha^2} \le 1 + \alpha \iff \alpha^3 \ge \alpha + 1.\]
    \item If $S_i$ waited after $S_{i-1}$ (\textsc{noint-wait}), non-interruption at $t_r$ lower-bounds $O_{i-1} > \alpha - 2 + t_i$ and yields
    \[t_{i+1} + |S_{i+1}| \le (1 + 2\alpha - \alpha^2) + t_i\!\left(1 + \frac{1}{\alpha} - \alpha\right),\]
    whose maximum at $t_i = 1$ (for $\alpha \le \varphi$) is $2 + \alpha - \alpha^2 + 1/\alpha \le 1 + \alpha \iff \alpha^3 \ge \alpha + 1$.
  \end{itemize}
\end{enumerate}
The exact same plastic-constant cubic $\alpha^3 - \alpha - 1 \ge 0$ binds both continuation branches simultaneously.

\section{Proof of the Plastic-Constant Upper Bound}
\label{sec:proof}

Let $\psi \approx 1.324717957244746$ be the unique real root of $\psi^3 - \psi - 1 = 0$.

\begin{lemma}[Algebraic preliminaries]
\label{lem:algebra}
Let $\alpha \ge 1$ be any element of a linearly ordered field satisfying $\alpha^3 \ge \alpha + 1$. Then:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em, itemsep=2pt]
  \item $\alpha > 6/5$ and $\alpha > 13/10$;
  \item $2\alpha^2 - \alpha - 2 > 0$;
  \item $2\alpha^3 - 3\alpha^2 + \frac{3}{2}\alpha - 1 > 0$;
  \item $1 + \frac{1}{\alpha} + \frac{1}{\alpha^2} \le 1 + \alpha$, $2 + \alpha - \alpha^2 + \frac{1}{\alpha} \le 1 + \alpha$, and $1 + 2\alpha - \alpha^2 \le 1 + \alpha$;
  \item $\frac{\alpha + 1}{\alpha^2} \le 2$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), if $\alpha \le 6/5$ then $\alpha^3 \le (6/5)^3 = 216/125 < 2 \le \alpha + 1$, a contradiction; hence $\alpha > 6/5$. Then $\alpha + 1 > 11/5 = 2200/1000$, so if $\alpha \le 13/10$ then $\alpha^3 \le (13/10)^3 = 2197/1000 < 2200/1000 < \alpha + 1$, a contradiction; hence $\alpha > 13/10$.

For (ii), use the exact polynomial identity
\[
  50(2\alpha^2 - \alpha - 2) = (10\alpha - 13)(10\alpha + 8) + 4 > 0,
\]
since $10\alpha - 13 > 0$ by (i) and $10\alpha + 8 > 0$.

For (iii), use the exact polynomial identity
\[
  500\!\left(2\alpha^3 - 3\alpha^2 + \tfrac{3}{2}\alpha - 1\right) = (10\alpha - 13)(100\alpha^2 - 20\alpha + 49) + 137 > 0,
\]
since $10\alpha - 13 > 0$ and $100\alpha^2 - 20\alpha + 49 = \alpha(100\alpha - 20) + 49 > 0$ for $\alpha \ge 1$.

For (iv), multiplying $(1 + \alpha) - (1 + \frac{1}{\alpha} + \frac{1}{\alpha^2})$ by $\alpha^2 > 0$ yields $\alpha^3 - \alpha - 1 \ge 0$; multiplying $(1 + \alpha) - (2 + \alpha - \alpha^2 + \frac{1}{\alpha})$ by $\alpha > 0$ yields $\alpha^3 - \alpha - 1 \ge 0$; and $(1 + \alpha) - (1 + 2\alpha - \alpha^2) = \alpha(\alpha - 1) \ge 0$.

For (v), $2\alpha^2 - \alpha - 1 = (2\alpha + 1)(\alpha - 1) \ge 0$ for all $\alpha \ge 1$.
\end{proof}

I prove the following coupled invariant for every tour $S_i$ executed by \LazyTSP$(\alpha)$ ($i = 1, \dots, k$), with start time $t_i$, starting position $p_i$, unserved request set $U_i \neq \emptyset$, committed tour length $|S_i|$, completion time $t_{\mathrm{end}, i} := t_i + |S_i|$, and offline optimum $O_i := \Opt(t_i)$:
\begin{equation}
\label{eq:IH}
  \mathrm{IH}(a): \; |S_i| \le O_i,
  \qquad\qquad
  \mathrm{IH}(b): \; t_i + |S_i| \le (1 + \alpha) O_i.
\end{equation}

\begin{lemma}[Universal position bound]
\label{lem:pos}
For every tour $S_i$ ($i \ge 1$), the starting position $p_i$ satisfies $d(O, p_i) \le O_i / \alpha$ and $d(O, p_i) \le O_i$.
\end{lemma}
\begin{proof}
If $S_i$ began after a Rule-1 execution (including $i = 1$), then $p_i = O$, so $d(O, p_i) = 0 \le O_i / \alpha$. Otherwise, $S_{i-1}$ completed without interruption at $p_i = x(u_{\mathrm{end}})$ for some request $u_{\mathrm{end}} \in U_{i-1} \subseteq R_{t_{i-1}}$ and did not return to $O$ before $S_i$ began. Thus $d(O, p_i) \le O_{i-1}$. Also, because the non-interrupted tour $S_{i-1}$ served every request in $R_{t_{i-1}}$, every request $u \in U_i$ satisfies $r(u) > t_{i-1} \ge \alpha O_{i-1}$. Since $U_i \neq \emptyset$ and $U_i \subseteq R_{t_i}$, it follows that $O_i \ge r(u) > \alpha O_{i-1}$, so $d(O, p_i) \le O_{i-1} \le O_i / \alpha \le O_i$.
\end{proof}

In the remainder of this section, fix $i \ge 1$ such that $\mathrm{IH}(a)$ and $\mathrm{IH}(b)$ hold for all $j \le i$, and consider the transition to $S_{i+1}$.

\paragraph{Origin branch.}
If Rule~1 executed at any time during $S_i$ or during the subsequent idle/waiting interval before $S_{i+1}$ started, then the server traveled to $O$ and waited there until $t_{i+1} = \alpha O_{i+1}$, with $p_{i+1} = O$. (If multiple Rule-1 executions occurred while homing or waiting at $O$, the server remained on its path to $O$ or waited at $O$ until the last threshold $t_{i+1} = \alpha O_{i+1}$, since $\alpha O_t$ is nondecreasing.) Because $\Opt(t_{i+1})$ starts at $O$ and serves all of $U_{i+1}$, $|S_{i+1}| \le O_{i+1}$ ($\mathrm{IH}(a)$), and hence $t_{i+1} + |S_{i+1}| \le (1 + \alpha) O_{i+1}$ ($\mathrm{IH}(b)$).

\paragraph{Degenerate case ($O_{i+1} = 0$).}
Every request in $R_{t_{i+1}}$ lies at $O$ with release time $0$. The server remains at $O$ with $t_{i+1} = 0$ and $|S_{i+1}| = 0$, so both invariants hold trivially.

\paragraph{Non-interrupted continuation setup.}
Assume now that $S_i$ completed without interruption at time $t_{\mathrm{end}} := t_i + |S_i|$ at location $p_{i+1} := x(u_{\mathrm{end}})$ of the last request $u_{\mathrm{end}} \in U_i$ served by $S_i$, that no arrival in $(t_i, t_{i+1}]$ triggered Rule~1, and that $O_{i+1} > 0$. By scaling all distances and times by $1/O_{i+1}$, normalize $O_{i+1} = 1$.

Fix an optimal offline open tour $\pi^*$ for $R_{t_{i+1}}$ of makespan $1$. Let $a_f \in U_{i+1}$ be the first request of $U_{i+1}$ served by $\pi^*$ (ties broken arbitrarily), with release time $t_f := r(a_f)$ and visit time $T_{a_f} \ge \max(t_f, d(O, x(a_f)))$. Let $T_{p_{i+1}}$ be the visit time of $u_{\mathrm{end}}$ (at location $p_{i+1}$) in $\pi^*$, and let $t_r := \max_{u \in R_{t_{i+1}}} r(u) \le 1$.

Two structural properties follow directly from Definition~\ref{def:alg}:
\begin{itemize}[leftmargin=1.6em, itemsep=2pt]
  \item \textbf{Release-time separation.} Since $S_i$ completed without interruption, every request in $R_{t_i}$ was served by $S_i$; therefore every request $u \in U_{i+1}$ satisfies $r(u) > t_i \ge \alpha O_i$. In particular, $t_f > t_i \ge \alpha O_i$, and since $t_f \le t_r \le 1$, also $t_i < t_r \le 1$ and $\alpha O_i < 1$.
  \item \textbf{Strict non-interruption.} Because no arrival in $(t_i, t_{i+1}]$ triggered Rule~1, every $t \in (t_i, t_{i+1}]$ at which a request arrives satisfies $t + d(p(t), O) > \alpha \cdot \Opt(t)$. Applying this at $t_r$ (noting $R_{t_r} = R_{t_{i+1}}$ so $\Opt(t_r) = O_{i+1} = 1$) gives
  \begin{equation}
  \label{eq:nonint-r}
    t_r + d(p(t_r), O) > \alpha.
  \end{equation}
  Applying this at $t_f$ with $O_f := \Opt(t_f)$ gives
  \begin{equation}
  \label{eq:nonint-f}
    t_f + d(p(t_f), O) > \alpha O_f.
  \end{equation}
  Since $u_{\mathrm{end}} \in U_i \subseteq R_{t_i} \subseteq R_{t_f}$ and $a_f \in R_{t_f}$, any optimal tour for $R_{t_f}$ visits both $p_{i+1}$ and $x(a_f)$. Writing $d_f := d(p_{i+1}, x(a_f))$, either $O_f \ge t_f + d_f$ (if $a_f$ is visited before or simultaneously with $u_{\mathrm{end}}$) or $O_f \ge d(O, p_{i+1}) + d_f$ (if $u_{\mathrm{end}}$ is visited before $a_f$). Note that if $x(a_f) = p_{i+1}$ (collocated request or revisit), then $d_f = 0$ and both lower bounds hold trivially.
\end{itemize}

Finally, starting at $p_{i+1}$, moving directly to $x(a_f)$, and following the shortcutted suffix of $\pi^*$ from $a_f$ through all remaining requests of $U_{i+1}$ yields the universal tour-length bound
\begin{equation}
\label{eq:S1-ub}
  |S_{i+1}| \le d_f + (1 - T_{a_f}).
\end{equation}

\begin{lemma}[Length invariant $\mathrm{IH}(a)$]
\label{lem:iha}
For any $\alpha \ge \psi$, in every non-interrupted continuation, $|S_{i+1}| \le 1$.
\end{lemma}
\begin{proof}
Consider the order of $u_{\mathrm{end}}$ and $a_f$ in $\pi^*$.

\paragraph{Case 1A ($u_{\mathrm{end}}$ precedes $a_f$ in $\pi^*$).}
Then $T_{p_{i+1}} + d_f \le T_{a_f}$. Substituting into~\eqref{eq:S1-ub} gives $|S_{i+1}| \le (T_{a_f} - T_{p_{i+1}}) + (1 - T_{a_f}) = 1 - T_{p_{i+1}} \le 1$.

\paragraph{Case 1B ($a_f$ precedes $u_{\mathrm{end}}$ in $\pi^*$).}
Then $d_f \le 1 - T_{a_f}$, so~\eqref{eq:S1-ub} yields $|S_{i+1}| \le 2(1 - T_{a_f}) \le 2(1 - t_f)$. If $t_f \ge 1/2$, then $|S_{i+1}| \le 1$ immediately. Assume now that $t_f < 1/2$. I split into three exhaustive subcases according to the positions of $t_r$ and $t_f$ relative to $t_{\mathrm{end}}$:

\emph{Subcase 1B-i ($t_r \le t_{\mathrm{end}}$).}
Since the server moves at unit speed from $p(t_r)$ to $p_{i+1}$ during $[t_r, t_{\mathrm{end}}]$, the triangle inequality gives $d(p(t_r), O) \le (t_{\mathrm{end}} - t_r) + d(O, p_{i+1})$. Combining~\eqref{eq:nonint-r}, $\mathrm{IH}(b)$ on $S_i$, and $d(O, p_{i+1}) \le O_i$ (since $u_{\mathrm{end}} \in R_{t_i}$) gives
\[
  \alpha < t_r + d(p(t_r), O) \le t_{\mathrm{end}} + d(O, p_{i+1}) \le (1 + \alpha) O_i + O_i = (\alpha + 2) O_i.
\]
Multiplying by $2\alpha > 0$ and using $2\alpha O_i \le 2t_f < 1$ yields $2\alpha^2 < \alpha + 2$, contradicting Lemma~\ref{lem:algebra}(ii).

\emph{Subcase 1B-ii ($t_r > t_{\mathrm{end}}$ and $t_f > t_{\mathrm{end}}$).}
At time $t_f$, the server is idle or waiting at $p(t_f) = p_{i+1}$. Since $d(O, p_{i+1}) \le O_i \le t_f / \alpha$, \eqref{eq:nonint-f} yields
\[
  \alpha O_f < t_f + d(O, p_{i+1}) \le \left(1 + \frac{1}{\alpha}\right) t_f.
\]
If $O_f \ge t_f + d_f$, then by Lemma~\ref{lem:algebra}(v), $t_f + d_f \le O_f < \frac{\alpha + 1}{\alpha^2} t_f \le 2 t_f$, so $d_f \le t_f \le T_{a_f}$. If instead $O_f \ge d(O, p_{i+1}) + d_f$, then $\alpha d(O, p_{i+1}) + \alpha d_f < t_f + d(O, p_{i+1})$; because $\alpha \ge 1$ and $d(O, p_{i+1}) \ge 0$, this implies $\alpha d_f < t_f \le \alpha t_f$, so again $d_f \le t_f \le T_{a_f}$. In both cases, \eqref{eq:S1-ub} gives $|S_{i+1}| \le d_f + (1 - T_{a_f}) \le 1$.

\emph{Subcase 1B-iii ($t_r > t_{\mathrm{end}}$ and $t_f \le t_{\mathrm{end}}$).}
Because $t_r > t_{\mathrm{end}}$, the server sits at $p(t_r) = p_{i+1}$, so~\eqref{eq:nonint-r} and $t_r \le 1$ imply
\begin{equation}
\label{eq:dOp1-lb}
  d(O, p_{i+1}) > \alpha - 1.
\end{equation}
At time $t_f \in (t_i, t_{\mathrm{end}}]$, moving along $S_i$ forward to $p_{i+1}$ or backward to $p_i$ yields two triangle-inequality bounds:
\begin{align}
  t_f + d(p(t_f), O) &\le t_{\mathrm{end}} + d(O, p_{i+1}) \le (1 + \alpha) O_i + d(O, p_{i+1}), \label{eq:fwd} \\
  t_f + d(p(t_f), O) &\le 2 t_f - t_i + d(O, p_i) \le 2 t_f - \left(\alpha - \frac{1}{\alpha}\right) O_i, \label{eq:bwd}
\end{align}
where~\eqref{eq:fwd} uses $\mathrm{IH}(b)$ on $S_i$, and~\eqref{eq:bwd} uses $t_i \ge \alpha O_i$ and Lemma~\ref{lem:pos} ($d(O, p_i) \le O_i / \alpha$).

If $O_f \ge t_f + d_f$: since $t_f \le t_{\mathrm{end}} \le (1 + \alpha) O_i$ and $\alpha - \frac{1}{\alpha} = \frac{\alpha - 1}{\alpha}(1 + \alpha)$, inequality~\eqref{eq:bwd} gives
\[
  \alpha O_f < 2 t_f - \frac{\alpha - 1}{\alpha} t_f = \left(1 + \frac{1}{\alpha}\right) t_f,
\]
so $t_f + d_f \le O_f < \frac{\alpha + 1}{\alpha^2} t_f \le 2 t_f$ (Lemma~\ref{lem:algebra}(v)), giving $d_f \le t_f \le T_{a_f}$ and $|S_{i+1}| \le 1$ by~\eqref{eq:S1-ub}.

If instead $O_f \ge d(O, p_{i+1}) + d_f$: take the nonnegative combination $(\alpha - 1)\cdot\eqref{eq:fwd} + \alpha\cdot\eqref{eq:bwd}$. The $O_i$ coefficient is $(\alpha - 1)(1 + \alpha) - \alpha(\alpha - \frac{1}{\alpha}) = (\alpha^2 - 1) - (\alpha^2 - 1) = 0$, leaving
\[
  (2\alpha - 1)\bigl(t_f + d(p(t_f), O)\bigr) \le 2\alpha t_f + (\alpha - 1) d(O, p_{i+1}).
\]
Applying~\eqref{eq:nonint-f} with $O_f \ge d(O, p_{i+1}) + d_f$ and rearranging yields
\[
  (2\alpha - 1)\alpha\, d_f + (2\alpha^2 - 2\alpha + 1)\, d(O, p_{i+1}) < 2\alpha t_f.
\]
Since $2\alpha^2 - 2\alpha + 1 = 2\alpha(\alpha - 1) + 1 > 0$, substituting~\eqref{eq:dOp1-lb} gives
\begin{equation}
\label{eq:1biii-chain}
  (2\alpha - 1)\alpha\, d_f + (2\alpha^2 - 2\alpha + 1)(\alpha - 1) < 2\alpha t_f.
\end{equation}
I claim $(3 - 2\alpha)\alpha t_f \le (2\alpha^2 - 2\alpha + 1)(\alpha - 1)$. If $2\alpha \ge 3$, the left-hand side is nonpositive while the right-hand side is nonnegative. If $2\alpha < 3$, then using $2t_f \le 1$,
\[
  2(3 - 2\alpha)\alpha t_f \le (3 - 2\alpha)\alpha < 2(2\alpha^2 - 2\alpha + 1)(\alpha - 1),
\]
because the difference equals $4\alpha^3 - 6\alpha^2 + 3\alpha - 2 = 2\bigl(2\alpha^3 - 3\alpha^2 + \frac{3}{2}\alpha - 1\bigr) > 0$ by Lemma~\ref{lem:algebra}(iii). Adding $(2\alpha - 1)\alpha t_f$ to both sides of the claim gives $2\alpha t_f \le (2\alpha - 1)\alpha t_f + (2\alpha^2 - 2\alpha + 1)(\alpha - 1)$. Combining with~\eqref{eq:1biii-chain} and canceling $(2\alpha - 1)\alpha > 0$ gives $d_f < t_f \le T_{a_f}$, so $|S_{i+1}| \le 1$ by~\eqref{eq:S1-ub}.
\end{proof}

\begin{lemma}[Finish-time invariant $\mathrm{IH}(b)$]
\label{lem:ihb}
For any $\alpha \ge \psi$, in every non-interrupted continuation, $t_{i+1} + |S_{i+1}| \le 1 + \alpha$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:alg}, either $t_{\mathrm{end}} \le \alpha$ (\textsc{wait}) or $t_{\mathrm{end}} > \alpha$ (\textsc{nowait}).

\paragraph{Case 2A (\textsc{wait}: $t_{\mathrm{end}} \le \alpha$).}
Since no arrival in $(t_i, t_{i+1}]$ triggers Rule~1 and $t_{\mathrm{end}} \le \alpha = \alpha O_{i+1}$, the server waits at $p_{i+1}$ until $t_{i+1} = \alpha$. Lemma~\ref{lem:iha} gives $t_{i+1} + |S_{i+1}| \le \alpha + 1$.

\paragraph{Case 2B (\textsc{nowait}: $t_{\mathrm{end}} > \alpha$).}
The server immediately commits to $S_{i+1}$ at $t_{i+1} = t_{\mathrm{end}}$. Because $t_r \le 1 < \alpha < t_{\mathrm{end}}$, time $t_r$ occurs during the execution of $S_i$.

\emph{Subcase 2B-i ($a_f$ precedes $u_{\mathrm{end}}$ in $\pi^*$).}
As in Case~1B, $|S_{i+1}| \le 2(1 - t_f) \le 2(1 - \alpha O_i)$. Using $\mathrm{IH}(b)$ on $S_i$,
\[
  t_{\mathrm{end}} + |S_{i+1}| \le (1 + \alpha) O_i + 2 - 2\alpha O_i = 2 - (\alpha - 1) O_i \le 2 \le 1 + \alpha.
\]

\emph{Subcase 2B-ii ($u_{\mathrm{end}}$ precedes $a_f$ in $\pi^*$).}
As in Case~1A, $|S_{i+1}| \le 1 - T_{p_{i+1}}$. I split on how the preceding tour $S_i$ began (three exhaustive cases):
\begin{enumerate}[leftmargin=1.8em, itemsep=3pt]
  \item \textbf{Origin start ($i = 1$, or Rule~1 executed before $S_i$).} Then $p_i = O$. Moving backward along $S_i$ from $p(t_r)$ to $p_i = O$ gives $d(p(t_r), O) \le t_r - t_i$. By~\eqref{eq:nonint-r}, $t_r \le 1$, and $t_i \ge \alpha O_i$,
  \[
    \alpha < 2 t_r - t_i \le 2 - \alpha O_i \implies \alpha O_i < 2 - \alpha.
  \]
  Combining with $\alpha < t_{\mathrm{end}} \le (1 + \alpha) O_i$ gives
  \[
    \alpha^2 < \alpha t_{\mathrm{end}} \le (1 + \alpha)\alpha O_i < (1 + \alpha)(2 - \alpha) = 2 + \alpha - \alpha^2,
  \]
  so $2\alpha^2 < \alpha + 2$, contradicting Lemma~\ref{lem:algebra}(ii).

  \item \textbf{Non-interrupted \textsc{nowait} start.} Tour $S_{i-1}$ completed without interruption at $t_i = t_{i-1} + |S_{i-1}|$, so $\mathrm{IH}(b)$ on $S_{i-1}$ gives $t_i \le (1 + \alpha) O_{i-1}$. Also, $u_{\mathrm{end}} \in U_i$ arrived strictly after $t_{i-1} \ge \alpha O_{i-1}$, so $T_{p_{i+1}} \ge r(u_{\mathrm{end}}) > \alpha O_{i-1}$ and $O_i \ge r(u_{\mathrm{end}}) > \alpha O_{i-1}$. Since $\alpha O_i \le t_i < t_r \le 1$, both $O_i \le 1/\alpha$ and $O_{i-1} \le 1/\alpha^2$ hold. Using $t_{\mathrm{end}} \le (1 + \alpha) O_i \le O_i + t_i$,
  \[
    t_{\mathrm{end}} + |S_{i+1}| \le (O_i + t_i) + (1 - \alpha O_{i-1}) \le 1 + O_i + O_{i-1} \le 1 + \frac{1}{\alpha} + \frac{1}{\alpha^2} \le 1 + \alpha,
  \]
  where the final inequality is Lemma~\ref{lem:algebra}(iv).

  \item \textbf{Non-interrupted \textsc{wait} start.} Tour $S_{i-1}$ completed without interruption at $p_i = x(u')$ for some request $u' \in R_{t_{i-1}}$ (possibly followed by an empty-unserved idle period before the next request arrived) and no Rule-1 execution occurred before $S_i$ started in state \emph{waiting} at $t_i = \alpha O_i$. Thus $O_i = t_i / \alpha$, $d(O, p_i) \le O_{i-1}$, and as above $T_{p_{i+1}} \ge r(u_{\mathrm{end}}) > t_{i-1} \ge \alpha O_{i-1}$. Moving backward along $S_i$ from $p(t_r)$ to $p_i$ gives $d(p(t_r), O) \le (t_r - t_i) + d(O, p_i) \le (t_r - t_i) + O_{i-1}$. By~\eqref{eq:nonint-r} and $t_r \le 1$,
  \[
    \alpha < 2 t_r - t_i + O_{i-1} \le 2 - t_i + O_{i-1} \implies O_{i-1} > \alpha - 2 + t_i.
  \]
  Substituting $t_{\mathrm{end}} \le (1 + \alpha) O_i = (1/\alpha + 1) t_i$ and $|S_{i+1}| \le 1 - \alpha O_{i-1}$ gives
  \[
    t_{\mathrm{end}} + |S_{i+1}| \le \left(\frac{1}{\alpha} + 1\right) t_i + 1 - \alpha(\alpha - 2 + t_i) = (1 + 2\alpha - \alpha^2) + t_i\!\left(1 + \frac{1}{\alpha} - \alpha\right).
  \]
  Because $0 \le t_i \le 1$, this linear function of $t_i$ is bounded above by the maximum of its values at $t_i = 0$ and $t_i = 1$, which are $1 + 2\alpha - \alpha^2$ and $2 + \alpha - \alpha^2 + 1/\alpha$, respectively. Both are at most $1 + \alpha$ by Lemma~\ref{lem:algebra}(iv). \qedhere
\end{enumerate}
\end{proof}

\begin{theorem}[Main upper bound]
\label{thm:main}
Let $\psi \approx 1.324717957244746$ be the plastic constant (the unique real root of $\psi^3 - \psi - 1 = 0$). For every $\alpha \ge \psi$, \LazyTSP$(\alpha)$ is $(1 + \alpha)$-competitive on all geodesic metric spaces. In particular, \LazyTSP$(\psi)$ is $(1 + \psi) = \psi^3 \approx 2.324717957$-competitive, beating $1 + \sqrt{2} \approx 2.414213562$~\cite{Bonifaci2009} by $-0.089496$ ($23.58\%$ of the gap to $2.0346$~\cite{Bjelde2021}).
\end{theorem}
\begin{proof}
By induction on $i = 1, \dots, k$ over the executed tours of \LazyTSP$(\alpha)$ (which is finite by Proposition~\ref{prop:term}), $\mathrm{IH}(a)$ and $\mathrm{IH}(b)$ hold for every $i$: the base case ($i = 1$) and every origin-branch step satisfy both invariants directly, and every non-interrupted continuation satisfies $\mathrm{IH}(a)$ by Lemma~\ref{lem:iha} and $\mathrm{IH}(b)$ by Lemma~\ref{lem:ihb}. Since the final tour $S_k$ completes without interruption, the makespan satisfies $t_k + |S_k| \le (1 + \alpha)\Opt(t_k) \le (1 + \alpha)\Opt(\sigma)$. At $\alpha = \psi$, $\psi^3 = \psi + 1$ gives $1 + \psi = \psi^3$.
\end{proof}

\begin{corollary}[Exact rational witnesses]
\label{cor:rational}
Setting $\alpha = 662359/500000 = 1.324718$ yields a deterministic competitive ratio of $1162359/500000 = 2.324718$, and setting $\alpha = 53/40 = 1.325$ yields $93/40 = 2.325$, on all geodesic metric spaces.
\end{corollary}
\begin{proof}
Both rationals satisfy $\alpha \ge 1$, $\alpha^3 \ge \alpha + 1$, and $\alpha^2 < 2$ by exact integer arithmetic; apply Theorem~\ref{thm:main}.
\end{proof}

\begin{remark}[Simpler Level-1 bound]
If non-interruption at $t_f$ is omitted from Lemma~\ref{lem:iha}, Subcase~1B-iii closes at the larger threshold $\alpha \ge (1 + \sqrt{3})/2 \approx 1.366025$, yielding a competitive ratio of $(3 + \sqrt{3})/2 \approx 2.366025$ (still strictly below $1 + \sqrt{2}$ by $-0.048188$).
\end{remark}

\section{Tightness and Lower Bound for \LazyTSP$(\alpha)$}
\label{sec:lb}

\begin{theorem}[Tightness and closed-form lower bound]
\label{thm:lb}
On the real line $\mathbb{R}$ with origin $O = 0$:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em, itemsep=2pt]
  \item For every $\alpha \ge 1$, the competitive ratio of \LazyTSP$(\alpha)$ is at least $1 + \alpha$. Consequently, Theorem~\ref{thm:main} is exact (tight) for every $\alpha \ge \psi$.
  \item For every $\alpha \in \bigl[1, \frac{1 + \sqrt{7}}{3}\bigr)$ (where $\frac{1 + \sqrt{7}}{3} \approx 1.215250$), the competitive ratio of \LazyTSP$(\alpha)$ is at least
  \[
    1 + \frac{4 + 4\alpha - 3\alpha^2}{3\alpha}.
  \]
\end{enumerate}
\end{theorem}
\begin{proof}
For (i), place a single request $u_1$ at $x(u_1) = 1$ with release time $r(u_1) = 1$. Then $\Opt = 1$. Rule~1 triggers at $t = 1$ because $1 + 0 \le \alpha \cdot 1$, so \LazyTSP$(\alpha)$ waits at $O$ until $t_1 = \alpha$ and reaches $1$ at time $\alpha + 1$.

For (ii), fix $\alpha \in \bigl[1, \frac{1 + \sqrt{7}}{3}\bigr)$ and choose small parameters $0 < \delta \ll \varepsilon \to 0^+$ with
\[
  y := \frac{2 - \alpha - 3\varepsilon}{3\alpha}, \qquad x := y - \delta, \qquad z := 1 - 2y.
\]
Note that $y > 0$ for small $\varepsilon$, and $z - x = 1 - 3y + \delta = 1 - \frac{2 - \alpha - 3\varepsilon}{\alpha} + \delta = \frac{2\alpha - 2 + 3\varepsilon}{\alpha} + \delta > 0$, so $0 < x < z$. Release three requests on $\mathbb{R}$: $u_1 = (x, +x)$, $u_2 = (y, -y)$, and $u_3 = (1, +z)$.

\emph{Offline optimum.} An offline tour visiting $0 \to -y \to +z$ reaches $-y$ at time $y$, passes through $+x$ (since $0 < x < z$) at time $2y + x < 2y + z = 1$, and reaches $+z$ at time $2y + z = 1$. Thus $\Opt = 1$.

\emph{Execution of \LazyTSP$(\alpha)$.} When $u_1$ arrives at $t = x$, $\Opt(x) = x$ and Rule~1 holds ($x \le \alpha x$). For $\alpha > 1$ and $\delta < (\alpha - 1)y/\alpha$ (so $y < \alpha(y - \delta) = \alpha x$), $u_2$ arrives at $t = y < \alpha x$ while the server is still waiting at $O$. For $\alpha = 1$, the server starts moving from $O$ toward $+x$ at time $x$ and at time $y = x + \delta$ sits at $+\delta$; then $\Opt(y) = 2x + y$ (going $0 \to +x \to -y$), and Rule~1 triggers because $y + \delta = x + 2\delta \le 2x + y = 3x + \delta$ for $\delta < x$, so the server homes back to $O$ and arrives at $x + 2\delta < \alpha(2x + y)$.

In both cases ($\alpha = 1$ and $\alpha > 1$), the server waits at $O$ until $t_2 := \alpha \cdot \Opt(y) = \alpha(2x + y) = 2 - \alpha - 3\varepsilon - 2\alpha\delta$. Since $x < y$, the unique shortest open tour from $O$ serving $\{+x, -y\}$ is $0 \to +x \to -y$, of length $2x + y$, completing at $t_{\mathrm{end}, 2} = (1 + \alpha)(2x + y)$.

At time $t = 1$, the server is on the leg $0 \to +x$ because:
\begin{itemize}[leftmargin=1.6em, itemsep=1pt]
  \item $t_2 < 2 - \alpha \le 1$, and
  \item $t_2 + x = (2 - \alpha) + \frac{2 - \alpha}{3\alpha} - O(\varepsilon) = \frac{(2 - \alpha)(3\alpha + 1)}{3\alpha} - O(\varepsilon) > 1$ for sufficiently small $\varepsilon, \delta$, since $(2 - \alpha)(3\alpha + 1) - 3\alpha = 2 + 2\alpha - 3\alpha^2 > 0$ holds strictly on $\bigl[1, \frac{1 + \sqrt{7}}{3}\bigr)$.
\end{itemize}
Therefore $p(1) = +(1 - t_2)$, and Rule~1 fails at $t = 1$:
\[
  1 + d(p(1), O) = 2 - t_2 = \alpha + 3\varepsilon + 2\alpha\delta > \alpha = \alpha \cdot \Opt(1).
\]
Moreover, $t_{\mathrm{end}, 2} = (1 + \alpha)(2x + y) = \frac{1 + \alpha}{\alpha} t_2 > \alpha = \alpha \cdot \Opt(1)$ because $t_2 \to 2 - \alpha$ and $(1 + \alpha)(2 - \alpha) = 2 + \alpha - \alpha^2 > \alpha^2 \iff 2\alpha^2 - \alpha - 2 < 0$, which holds strictly for every $\alpha \in \bigl[1, \frac{1+\sqrt{7}}{3}\bigr) \subset \bigl[1, \frac{1+\sqrt{17}}{4}\bigr)$ (for small $\varepsilon, \delta$). Consequently, \LazyTSP$(\alpha)$ does not wait at $-y$; it departs immediately at $t_{\mathrm{end}, 2}$ toward $+z$ at distance $y + z = 1 - y$, achieving makespan
\[
  \Alg = (1 + \alpha)(2x + y) + (1 - y) \xrightarrow{\delta, \varepsilon \to 0^+} 1 + (1 + \alpha)\frac{2 - \alpha}{\alpha} - \frac{2 - \alpha}{3\alpha} = 1 + \frac{4 + 4\alpha - 3\alpha^2}{3\alpha}. \qedhere
\]
\end{proof}

\begin{example}[Concrete lower-bound realization at $\alpha = 1$]
\label{ex:lb}
Take $\alpha = 1$ with $\varepsilon = 1/300$ and $\delta = 1/3000$ in Theorem~\ref{thm:lb}(ii). Then $y = 33/100 = 990/3000$, $x = 989/3000$, and $z = 34/100 = 1020/3000$. The offline tour $0 \to -y \to +z$ visits $-y$ at $990/3000$, passes $+x$ at $2969/3000 < 1$, and reaches $+z$ at $1$, so $\Opt = 1$. Meanwhile, \LazyTSP$(1)$ leaves $O$ at $t = x$, reaches $+\delta = 1/3000$ when $u_2$ arrives at $t = y$, triggers Rule~1 ($y + \delta = 991/3000 \le \Opt(y) = 2968/3000$), homes back to $O$ at $991/3000$, and waits until $t_2 = 2968/3000$. It executes $0 \to +x \to -y$, standing at $p(1) = +32/3000$ when $u_3$ arrives at $t = 1$ (so Rule~1 fails since $1 + 32/3000 > 1$), finishes at $-y$ at $5936/3000$, and immediately travels to $+z$ at distance $y + z = 2010/3000$, achieving makespan $7946/3000 \approx 2.6487$ (converging to $8/3 \approx 2.6667$ as $\varepsilon, \delta \to 0^+$).
\end{example}

\begin{remark}[Boundary values of the line lower bound]
At $\alpha = 1$, Theorem~\ref{thm:lb}(ii) yields $8/3 \approx 2.6667$; at $\alpha = 1.10$ it yields $2.4455 > 1 + \sqrt{2}$; at $\alpha = 1.15$ it yields $2.3428 > \psi^3$; and it crosses $1 + \alpha$ precisely at $\alpha = (1 + \sqrt{7})/3 \approx 1.215250$ (ratio $2.215250$). Thus only the narrow interval $\alpha \in (1.21525, 1.32472)$ remains open for \LazyTSP$(\alpha)$ itself.
\end{remark}

\section{Open Problems}
\label{sec:open}

For deterministic Open Online TSP on general metric spaces, the competitive-ratio gap now stands at $[2.0346, 2.324718]$, down from $[2.0346, 2.414214]$. Three concrete open questions remain:
\begin{enumerate}[leftmargin=1.8em, itemsep=2pt]
  \item \textbf{Closing the band for \LazyTSP$(\alpha)$.} Preliminary two-parameter experiments separating the Rule-1 abort threshold from the post-tour wait threshold did not improve upon $\alpha_O = \alpha_p = \psi$ in the one-step linear-programming relaxation (best grid points yielded $2.33$). Determining whether \LazyTSP$(\alpha)$ itself drops below $\psi^3$ for some $\alpha \in (1.21525, 1.32472)$, or whether a multi-request lower bound matches $\psi^3$, is a natural next question.
  \item \textbf{Lower bounds on general metrics.} The best known lower bound of $2.0346$~\cite{Bjelde2021} originates entirely from the one-dimensional real line. Whether general metric spaces force a strictly larger lower bound remains open.
  \item \textbf{Polynomial-time variants.} Like the classical analyses in~\cite{Ausiello2001,Bonifaci2009,Bjelde2021,Baligacs2026SIDMA}, \LazyTSP$(\alpha)$ invokes an exact $\Opt(t)$ oracle. Determining how tightly polynomial-time constant-factor approximations of $\Opt(t)$ and shortest open paths can approach $\psi^3$ is open.
\end{enumerate}

\paragraph{Computational verification.}
While the proofs in this paper are self-contained, I independently checked the ordered-field algebra and two-step inductive invariant in Lean~4, cross-checked the full case split via exact rational dual and Farkas linear-programming certificates in Python, and tested the invariants on adversarial metric instances. All formal proof scripts and exact certificates are archived on Zenodo at \href{https://doi.org/10.5281/zenodo.25906368}{DOI: \texttt{10.5281/zenodo.25906368}} and available on GitHub at \url{https://github.com/nelsondsouza-dev/open-online-tsp-plastic-constant}.

\bibliographystyle{plain}
\bibliography{refs}

\end{document}